\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=1in]{geometry}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,booktabs,needspace}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[dvipsnames]{xcolor}
\definecolor{inkblue}{RGB}{24,61,112}
\definecolor{inkred}{RGB}{129,38,39}
\definecolor{inkgreen}{RGB}{17,90,65}
\usepackage[colorlinks,linkcolor=inkred,citecolor=inkgreen,urlcolor=inkblue,
 bookmarksopen,bookmarksnumbered,pdfencoding=auto,hypertexnames=false,
 pdftitle={From weight-two paramodular newforms to abelian varieties at arbitrary level},
 pdfauthor={Kun He and Wenjie Jian}]{hyperref}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\usepackage{thmtools,thm-restate}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\setlist[enumerate]{leftmargin=2em,label=\textup{(\roman*)}}
\allowdisplaybreaks
\newcommand{\Q}{\mathbf Q}
\newcommand{\R}{\mathbf R}
\newcommand{\C}{\mathbf C}
\newcommand{\Z}{\mathbf Z}
\newcommand{\A}{\mathbf A}
\newcommand{\Ql}{\overline{\mathbf Q}_{\ell}}
\newcommand{\GalF}{\Gamma_F}
\newcommand{\frN}{\mathfrak N}
\newcommand{\calP}{\mathcal P}
\newcommand{\calA}{\mathcal A}
\newcommand{\calB}{\mathcal B}
\newcommand{\calH}{\mathcal H}
\newcommand{\calX}{\mathcal X}
\newcommand{\GSp}{\mathrm{GSp}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\HT}{\mathrm{HT}}
\newcommand{\WD}{\mathrm{WD}}
\newcommand{\spin}{\mathrm{spin}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\rec}{\operatorname{rec}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ind}{\operatorname{ind}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Swan}{\operatorname{Sw}}
\newcommand{\Aut}{\operatorname{Aut}}
\title{From weight-two paramodular newforms\\to abelian varieties at arbitrary level}
\author{Kun He\thanks{Renmin University of China. \href{mailto:hekun2023@ruc.edu.cn}{\texttt{hekun2023@ruc.edu.cn}}}
\and Wenjie Jian\thanks{Beijing Institute of Technology. \href{mailto:1120233310@bit.edu.cn}{\texttt{1120233310@bit.edu.cn}}}}
\date{January 1, 2027}
\begin{document}
\maketitle

\begin{abstract}
We prove the converse to paramodularity for rational weight-two nonlift newforms of genus two at every level.
Using OpenAI's preprints on reciprocity and on the Fontaine--Mazur conjecture in weights zero and one, we recover a unique simple isogeny class over the ground field.
Over the rationals it is either an abelian surface with endomorphism ring $\Z$ or an abelian fourfold with multiplication by an indefinite quaternion division algebra.
This gives the Brumer--Kramer bijection with the indefinite restriction, including all bad Euler factors.
Over a totally real field we obtain a correspondence for representations of general type without a rationality assumption on the Hecke eigenvalues, keeping track of an embedding of the center of the endomorphism algebra.
We give two tests for the quaternionic case, one from the local spin parameter at places of nonzero monodromy and one from orders of vanishing of Artin twists.
\end{abstract}

\section{Introduction}\label{sec:intro}

A paramodular newform of weight two and genus two has a spin Euler polynomial of degree four at every good prime. Suppose its Hecke eigenvalues are rational and the form is orthogonal to the Gritsenko lifts. Can one recover an abelian surface from these polynomials? There is a second possibility. A simple abelian fourfold can have the square of the prescribed polynomial at every good prime. The distinction concerns the multiplicity of a single irreducible representation inside a Tate module after extension of scalars.

Brumer and Kramer first proposed a correspondence with surfaces
\cite[Conjecture~1.1]{BK}. Their revised formulation
\cite[Definition~8.1 and Conjecture~8.2]{BK} includes fourfolds whose rational endomorphism algebra over $\Q$ is a nonsplit quaternion algebra over $\Q$. This wording allows the Hamilton algebra at the real place. The distinction at infinity matters even if one compares Euler factors only outside a finite set. Boxer, Calegari, Gee and Pilloni exhibited the obstruction in a quaternion group example \cite[\S10.4.1]{BCGP}. Florit Zacar\'ias explicitly requires indefiniteness in \cite[Conjecture~0.0.7]{Florit}. Bhattacharjee proved the exclusion of the definite case and the forward implication in the indefinite case \cite[Theorem~B]{Deep}.

\subsection{The correspondence over the rationals}

We use the paramodular group $K(N)$ of polarization type $(1,N)$, as in \cite[\S1]{BK}. Let $\calP_N$ consist of the complex lines spanned by holomorphic cuspidal Hecke newforms in $S_2(K(N))$ with rational Hecke eigenvalues, perpendicular to the image of the Gritsenko lift from Jacobi cusp forms of weight two and index $N$. Newness means exact level in the paramodular newform theory. We specify the operators in \cref{sec:classical}.

All endomorphisms and isogenies are taken over the indicated ground field. Write $\End_F^0 A=\End_F A\otimes_{\Z}\Q$. For $N\geq1$ consider the following two sets of $\Q$-isogeny classes.
\begin{itemize}[leftmargin=3.9em]
 \item[$\calA_N$] Abelian surfaces $A/\Q$ of conductor $N$ with $\End_{\Q} A=\Z$.
 \item[$\calB_N^+$] Abelian fourfolds $B/\Q$ of conductor $N^2$ for which $\End_{\Q}^0 B$ is a quaternion division algebra over $\Q$ split at the real place.
\end{itemize}
No polarization is part of the data. We use the finite parts of $L$-functions in the arithmetic normalization with center $s=1$. Thus the spin factor at $p$ for $f$ is the standard factor of its unitary spin transfer at $s-1/2$.

\begin{restatable}[Paramodular converse at exact level]{theorem}{rationaltheorem}\label{thm:q}
For every $N\geq 1$ there is a bijection
\[
             \calP_N \ \longleftrightarrow\ \calA_N\sqcup\calB_N^+ .
\]
For $\C f\in\calP_N$ and $A$ in the indicated union, the match is characterized by
\begin{equation}\label{eq:q}
 L_p(A,s)=L_p(f,\spin,s)^d \quad\text{for almost all }p,
 \qquad d=\begin{cases}
 1 & \text{on }\calA_N,\\
 2 & \text{on }\calB_N^+ .
 \end{cases}
\end{equation}
For a matched pair the equality holds at every prime.
\end{restatable}

There is no squarefreeness condition on $N$. For example, if some $p$ divides $N$ exactly once, then $\calB_N^+$ is empty by \cite[Proposition~8.4]{BK}, and the theorem recovers a surface. We will also deduce this special case from the spin parameter in \cref{sec:toric}. We give the obstruction to enlarging $\calB_N^+$ in \cref{sec:definite}.

\subsection{Prior work and scope}

\paragraph{From geometry to forms.}
Examples include the surface of conductor $277$ in \cite[Theorem~1.2.1]{typical} and the construction from Bianchi forms in \cite[\S9]{Bianchi}. The packet argument in \cite[Lemma~10.3.1]{BCGP} gives the requisite newform for surfaces satisfying the modularity hypotheses there. See also \cite{BCGP2} for subsequent modularity theorems. The recent preprints of Hu \cite[Corollary~1.2]{Hu} and Bhattacharjee \cite[Theorem~A]{Deep} give the map on all of $\calA_N$. Bhattacharjee also obtains the map on $\calB_N^+$, the surface direction over totally real fields and bijectivity at prime levels below $600$ and composite squarefree levels below $300$ \cite[Theorems~B--D]{Deep}. Our aim over $\Q$ is surjectivity of the geometric construction onto $\calP_N$ at arbitrary level.

\paragraph{From forms to geometry.}
The conditional argument of \cite[Lemma~10.3.2]{BCGP} predicts the two possible dimensions for rational data using conjectures on motives and irreducibility. There is now a general weight-one correspondence for $\GL_n$ in the public Lean source of \texttt{constantterm} \cite{gln}. It includes marked simple varieties, the index bound at a real place, the trace field and local compatibility. Wu \cite[\S2]{Wu} explains that statement in classical terms and applies it in rank two \cite[Theorem~1]{Wu}. We give a derivation of the rank-four facts we use from OpenAI's arithmetic tensor curve preprints \cite{VII,VIII,XVII}. We use their theorems as literature inputs. In particular we do not claim a new realization theorem for geometric representations.

Brumer and Kramer also proposed a product over coefficient embeddings in \cite[Conjecture~1.4]{BK} for the commutative case with a prescribed maximal order. We work up to isogeny with rational endomorphism algebras and allow multiplicity two. For varieties genuinely of $\GL_n$-type, Fit\'e, Florit and Guitart give trace and descent results \cite[Propositions~6.2 and~6.4]{FFG}. Their sign results \cite[Theorems~7.2 and~7.5]{FFG} treat the geometrically first-kind case at the indicated split coefficient places. In rank four over $\Q$, Florit Zacar\'ias \cite[Theorem~5.8.1, Proposition~5.8.3 and Remark~5.8.4]{Florit} studies the endomorphisms under a matching hypothesis for such a variety and gives the rational dichotomy. Our construction supplies the match and allows geometric isogeny factors of smaller type.

\paragraph{The symplectic restriction.}
Which marked varieties correspond to symplectic representations of rank four? If $U$ occurs with multiplicity $d$, an alternating form on the full isotypic component need not induce one on $U$. The other factor in the pairing is a form on the multiplicity space. Its adjoint involution is the Rosati involution on a split matrix block. This identifies the sign of $U$ simultaneously at all coefficient embeddings. The same division algebra then constrains both the local Weil action on the torus of a semistable model and the multiplicities of Artin representations in the group of rational points.

We first state the correspondence over totally real fields and give its proof in terms of two propositions. We prove the arithmetic proposition in \cref{sec:rec,sec:sign,sec:local} and the packet proposition in \cref{sec:packets}. We return to classical newforms in \cref{sec:classical}. The two tests for the quaternionic case are in \cref{sec:toric,sec:orders}.

\section{The correspondence with a marked center}\label{sec:real}

Let $F$ be totally real, $\GalF=\Gal(\overline F/F)$ and $q_v$ the size of the residue field at a finite place $v$. We work with representations over $F$ to avoid choices of connected components of a Hilbert--Siegel modular variety. Set
\[
     I_1=\Ind_{\C^\times}^{W_{\R}}(z\mapsto z/|z|).
\]
Let $\calX(F)$ consist of the unitary cuspidal representations $\Pi$ of $\GL_4(\A_F)$ with parameter $I_1\oplus I_1$ at each real place and with
\begin{equation}\label{eq:pole}
               L^S(s,\Pi,\wedge^2)\quad\text{having a pole at }s=1 .
\end{equation}
Here $S$ is a finite set containing the infinite places and all ramified places. We will see directly that enlarging $S$ does not change the condition. This is symplectic type with multiplier one.

Let $\calH(F)$ consist of the cuspidal automorphic representations $\pi$ of $\GSp_4(\A_F)$ with trivial central character satisfying the following conditions.
\begin{enumerate}
\item They have general type in the sense of \cite[\S2.9]{BCGP}. Their spin transfer is cuspidal of symplectic type with multiplier one, with matching local parameters everywhere.
\item The real members are the holomorphic limits of discrete series of scalar weight two.
\item At every finite place there is a nonzero vector fixed by a paramodular subgroup $K_v(\mathfrak p_v^a)$ for some $a\geq 0$.
\end{enumerate}
We write $\frN(\pi)=\prod_{v<\infty}\mathfrak p_v^{a_v(\pi)}$ with the \emph{minimal} such exponents. For the transfer $\Pi$ we write $P_{\pi,v}=P_{\Pi,v}$, where
\begin{equation}\label{eq:spin}
 P_{\Pi,v}(q_v^{-s})=L_v(s-\tfrac12,\Pi_v)^{-1}.
\end{equation}
At a spherical place with unitary Satake class $A_v(\Pi)$ this is the polynomial
$\det(1-q_v^{1/2}A_v(\Pi)X)$ evaluated at $X=q_v^{-s}$. Write $E_\pi$ for the field generated over $\Q$ by $q_v^{1/2}\tr A_v(\Pi)$ at these places.

On the other side let $\calA(F)$ consist of pairs $(A,\eta)$ up to compatible $F$-isogeny. Here $A$ is $F$-simple, $D=\End_F^0 A$ has totally real center $E$, and $\eta:E\hookrightarrow\C$ is an embedding. Put $g=[E:\Q]$ and $d^2=[D:E]$. The requirements are
\begin{equation}\label{eq:objects}
 \dim A=2dg,\qquad
 \begin{cases}
 D=E & (d=1),\\
 D\text{ a quaternion division algebra split at every real place of }E & (d=2).
 \end{cases}
\end{equation}
Compatibility means that the center isomorphism induced by an isogeny respects the two embeddings. Conjugating by a different isogeny changes the isomorphism of algebras by an inner automorphism, which acts trivially on the center.

\begin{theorem}[Totally real fields]\label{thm:real}
There is a bijection $\calH(F)\longleftrightarrow\calA(F)$. For a matched pair one has $E_\pi=\eta(E)$, even after deleting any finite set of traces. At every finite place $v$ there is a polynomial $P_v\in E[X]$ such that
\begin{equation}\label{eq:product}
 P_{\pi,v}=\eta(P_v),\qquad
 P_{A,v}=\prod_{\sigma:E\hookrightarrow\C}\sigma(P_v)^d,
 \qquad \mathfrak f_A=\frN(\pi)^{dg}.
\end{equation}
Here $P_{A,v}$ is the inverse local Euler polynomial of $A$ and $\mathfrak f_A$ is its conductor ideal. The $g$ markings of a fixed isogeny class give $g$ distinct representations, with conjugate arithmetic polynomials and the same exact level.
\end{theorem}

We separate the construction into two steps so that the role of general type is explicit.

\begin{proposition}[Arithmetic step]\label{prop:ar}
There is a bijection $\calX(F)\longleftrightarrow\calA(F)$ under which the trace-field and polynomial assertions of \cref{thm:real} hold for $\Pi$, and $\mathfrak f_A=\mathfrak f_\Pi^{dg}$, where $\mathfrak f_\Pi$ is the conductor of the four-dimensional parameter. The match is characterized by one simple Tate constituent with the prescribed marking, as in \eqref{eq:match}.
\end{proposition}

\begin{proposition}[Packet step]\label{prop:pkt}
Spin transfer gives a bijection $\calH(F)\longrightarrow\calX(F)$ with $\frN(\pi)=\mathfrak f_\Pi$. Each representation on the left occurs with multiplicity one and has a one-dimensional space at the prescribed holomorphic weight and minimal finite levels.
\end{proposition}

\begin{proof}[Proof of \cref{thm:real} from the propositions]
Given $\pi$, transfer it to $\Pi$ and apply \cref{prop:ar}. Given $(A,\eta)$, the marking picks a single $\Pi$ and \cref{prop:pkt} prescribes one member at every place. Both steps are bijective, and the conductor identities compose to give \eqref{eq:product}. If two markings gave the same representation, their embeddings would agree on the cofinite set of arithmetic traces generating $E$, hence on $E$.
\end{proof}

\section{The four-dimensional representation}\label{sec:rec}

Fix a prime $\ell$ and an isomorphism $\iota:\Ql\xrightarrow{\sim}\C$. Use the covariant rational Tate module $V_\ell A$ and give the cyclotomic character $\chi_\ell$ Hodge--Tate label $1$. Let $\Phi_v$ lift arithmetic Frobenius. In the conventions of \cite[\S2]{VIII}, $|\Phi_v|_v=q_v$ and the Satake value of the norm character at geometric Frobenius is $q_v^{-1}$. These two choices determine the sign of the half twist below.

\subsection{Reciprocity in this weight}

We use \cite[Theorem~18.1]{VIII} for irreducible geometric $\Ql$-representations, that is, continuous representations defined over a finite extension of $\Q_\ell$, unramified almost everywhere and de Rham above $\ell$. The theorem matches these with $L$-algebraic cuspidal representations $\Sigma$. For a representation $U$ of arithmetic weight $w$ it gives
\begin{align}
 \rec_v(\Sigma_v)&\simeq\iota\WD_v(U) \qquad(v<\infty),\label{eq:match}\\
 \rec_\tau(\Sigma_\tau)|_{\C^\times}
   &=\bigoplus_{a\in\HT_{\iota^{-1}\tau}(U)}z^a\bar z^{w-a}
                \qquad(\tau:F\hookrightarrow\R).\label{eq:ht}
\end{align}
The finite comparison includes the monodromy operator and uses potentially semistable periods above $\ell$. The theorem allows repeated labels and is compatible with duals, tensor operations and restriction. The cyclotomic character corresponds to the norm. We use these statements, including the converse direction, at the version specified in the references.

\begin{lemma}\label{lem:rec}
The assignment $\Sigma=\Pi|\det|^{1/2}$ in \eqref{eq:match} identifies unitary cuspidal $\Pi$ with real parameters $I_1\oplus I_1$ everywhere at infinity with irreducible geometric $U$ of dimension four having
\[
                   \HT_{\tau}(U)=\{0,0,1,1\}
                   \quad\text{at every }\tau:F\hookrightarrow\Ql .
\]
\end{lemma}

\begin{proof}
On $\C^\times$ the twist multiplies each character by $|z|$. Thus the four characters become $z,z,\bar z,\bar z$. They are algebraic of weight one and give the claimed labels. Conversely, at a real embedding the list of labels is invariant under $a\mapsto w-a$ by \cite[Theorem~18.1(ii)]{VIII}. Its minimum and maximum sum to $1$, so $w=1$. Removing the half twist gives a unitary cusp form. The two distinct characters $z/|z|$ and $\bar z/|z|$ occur twice each and are interchanged by $j\in W_{\R}\setminus\C^\times$. A basis for the first eigenspace together with its images under $j$ gives two copies of $I_1$, since $j^2=-1$.
\end{proof}

\subsection{The multiplier and the sign}

The symmetry $\alpha\mapsto q_v/\alpha$ of the multiset of arithmetic Frobenius eigenvalues at each good place alone does not distinguish the two signs of a pairing. The exterior square distinguishes the two cases with the multiplier held fixed.

\begin{lemma}\label{lem:pole}
For a pair as in \cref{lem:rec},
\begin{equation}\label{eq:wedge}
 -\ord_{s=1} L^S(s,\Pi,\wedge^2)
       =\dim_{\Ql}(\wedge^2 U\otimes\chi_\ell^{-1})^{\GalF}.
\end{equation}
In particular \eqref{eq:pole} holds exactly when $U$ admits a nondegenerate equivariant alternating pairing with values in $\Ql(1)$. In this case $\Pi^\vee\simeq\Pi$.
\end{lemma}

\begin{proof}
The Zariski closure of the image on $U$ is reductive. Its connected unipotent radical has a nonzero fixed vector, so normality and irreducibility make it act trivially. Thus the exterior square is semisimple, and twisting by a character preserves semisimplicity. The operations in \cite[Theorems~15.3 and~18.1]{VIII} match $\wedge^2 U\otimes\chi_\ell^{-1}$ with the cuspidal list for $\wedge^2\Pi$. Indeed the two half twists in $\wedge^2\Sigma$ cancel the inverse norm. The list is unitary by Theorem~15.3, and the multiplicity of the trivial character equals the dimension on the right of \eqref{eq:wedge}.

The only pole at $1$ among the completed factors of this list is the simple pole for the trivial character. No factor vanishes there. These assertions follow, for instance, from \cite[Theorem~1.1]{VII}. By \cite[Theorem~1.2]{VII} the local parameters are tempered, so the finitely many omitted factors, including those at infinity, are finite and nonzero at $1$. This proves \eqref{eq:wedge}.

An invariant bivector gives a skew map $U^\vee(1)\to U$. Any nonzero such map is invertible and its inverse gives the asserted pairing. Conversely one can invert a nondegenerate alternating form. Schur's lemma bounds the dimension by one. Finally $U^\vee(1)\simeq U$ implies $\Sigma^\vee|\det|\simeq\Sigma$ by reciprocity, giving the last assertion. Moreover $\det U=\chi_\ell^2$ by taking the square of the alternating form in the exterior algebra. Thus $\Sigma$ has central character $|\cdot|^2$, and $\Pi$ has trivial central character.
\end{proof}

\section{Isogeny factors and the Rosati involution}\label{sec:sign}

The arithmetic part of the proof starts with a single symplectic $U$. The realization theorem supplies a simple variety. To determine its dimension and endomorphisms one must retain the other constituents of its Tate module.

\subsection{Realization and multiplicity}

The union of the sets of labels in \cref{lem:rec} is exactly $\{0,1\}$. By \cite[Theorem~1.1]{XVII} there is an abelian variety $A$, simple over $F$ and unique up to $F$-isogeny, whose scalar-extended Tate module contains $U$. In particular the variety is defined over the original field. The descent in \cite[\S7.1]{XVII} takes a simple factor of a Weil restriction. If two simple factors contain $U$, semisimplicity gives a nonzero intertwiner of their Tate modules over $\Ql$. The intertwining equations are linear over $\Q_\ell$, so there is one over $\Q_\ell$. Faltings's theorem yields a nonzero homomorphism over $F$, necessarily an isogeny.

For the moment $D=\End_F^0 A$ is an arbitrary division algebra with center $E$. Keep $g=[E:\Q]$ and $d^2=[D:E]$. By \cite[Corollary~7.1]{XVII}, for every rational prime $l$ we have
\begin{equation}\label{eq:blocks}
 V_l A\otimes_{\Q_l}\overline{\Q}_l
    \simeq\bigoplus_{\sigma:E\hookrightarrow\overline{\Q}_l}
                      U_{l,\sigma}^{\oplus d},
 \qquad
 \dim U_{l,\sigma}=4,\qquad \dim A=2dg .
\end{equation}
The types in this decomposition are absolutely irreducible and pairwise nonisomorphic. The index $\sigma$ describes the scalar action of $E$. The occurrence of $U$ selects one $\sigma$ at $l=\ell$, and we set $\eta=\iota\sigma$.

Here is the same calculation when starting with a simple $A$ of dimension $2dg$. Faltings's semisimplicity and endomorphism theorems \cite[Theorem~2.2]{Zywina} identify the commutant after scalar extension with
\[
        D\otimes_\Q\overline{\Q}_l=\prod_{\sigma}M_d(\overline{\Q}_l).
\]
Each factor acts on the multiplicity space of a different simple type. Every central block has dimension $2\dim A/g=4d$ by comparison with $H_1(A(\C),\Q)$, a vector space over $E$. This proves \eqref{eq:blocks} in this direction as well. Each constituent is geometric with labels in $\{0,1\}$, by smooth proper base change and filtered de Rham comparison for first homology, as in \cite[p.~13]{XVII}.

\begin{lemma}[The real-place bound]\label{lem:index}
For a simple $A$ as in \eqref{eq:blocks}, one has $d\mid 2$.
\end{lemma}
\begin{proof}
Choose a real embedding of $F$. On $H=H_1(A(\C),\Q)$ complex conjugation $c$ commutes with $D$. On $H_\R$ it anticommutes with the complex structure, which therefore exchanges its eigenspaces. Hence $H^{c=1}$ has rational dimension $\dim A$. It is a left vector space over $D$, so
\[
               d^2g=\dim_\Q D\ \mid\ \dim A=2dg .
\]
\end{proof}

This is the rank-four instance of the real-place divisibility in \cite{gln}. It requires no disjointness of $E$ and $F$.

\subsection{The sign on a single constituent}

For fourfolds with center $\Q$ the multiplicity-space argument appears in Bhattacharjee \cite[Lemmas~7.1--7.2]{Deep}. Here we start with one marked constituent, determine the center and propagate its sign to all embeddings.

\Needspace{8\baselineskip}
\begin{proposition}\label{prop:sign}
For an $F$-simple $A$ satisfying \eqref{eq:blocks}, the following are equivalent.
\begin{enumerate}
\item Some $U_{l,\sigma}$ admits a nondegenerate alternating pairing of multiplier $\chi_l$.
\item The center is totally real and $D$ satisfies \eqref{eq:objects}.
\item Every $U_{l,\sigma}$ admits such a pairing, with its own cyclotomic character.
\end{enumerate}
\end{proposition}

\begin{proof}
Take a polarization over $F$, for example from an ample line bundle over $F$. Write $\dagger$ for its Rosati involution and $e$ for the alternating Weil pairing on rational Tate modules. We use
\[
      e(ax,y)=e(x,a^\dagger y),\qquad
      \operatorname{Tr}(aa^\dagger)>0\quad(0\ne a\in D)
\]
from \cite[Ch.~I, \S14, Theorem~14.3]{Milne}. The trace is the trace on rational homology. Positivity persists on $D\otimes_\Q\R$ since the rational Gram matrix is positive semidefinite by density and has no kernel over $\Q$.

\paragraph{The center.}
Assume (i). Write $U=U_{l,\sigma}$. Since $U^\vee(1)\simeq U$, the $U$-isotypic space pairs trivially with every other block. Its own pairing is therefore nondegenerate. For $a\in E$ the adjoint identity gives $\sigma(a)=\sigma(a^\dagger)$, so $\dagger$ fixes $E$ pointwise. On $E$ the trace form is a positive multiple of $a\mapsto\operatorname{Tr}_{E/\Q}(a^2)$. A complex factor in $E\otimes_\Q\R$ would give a negative value by taking a purely imaginary element supported on that factor. Thus $E$ is totally real.

Conversely, if $E$ is totally real, positivity forces $\dagger$ to fix every factor of $E\otimes_\Q\R$. An exchanged pair would give a nonzero idempotent $x$ with $xx^\dagger=0$. Thus in both directions the central blocks in \eqref{eq:blocks} are mutually orthogonal, by applying the adjoint identity to their central idempotents.

\paragraph{The multiplicity space.}
Write one block as $U\otimes M$ with $\dim M=d$ and trivial Galois action on $M$. Nondegeneracy and Schur's lemma give a factorization $e=b_U\otimes b_M$ on this block. Indeed $\Hom_{\GalF}(U,U^\vee(1))$ has dimension one. Transposition acts on this line by a sign, and the other factor has the opposite sign. Both forms are nondegenerate. The adjoint on $\End(M)$ is the scalar extension of $\dagger$ on $D$. Consequently
\begin{equation}\label{eq:fixed}
 \dim_E D^{\dagger=1}
 =\begin{cases}
 d(d+1)/2 & b_U\text{ alternating},\\
 d(d-1)/2 & b_U\text{ symmetric}.
 \end{cases}
\end{equation}
Indeed multiplication by a Gram matrix of $b_M$ identifies self-adjoint matrices with symmetric or skew matrices, respectively. The left side is independent of $l$ and $\sigma$, since fixed spaces commute with extension of scalars.

\paragraph{The real factors.}
By \cref{lem:index} only $d=1,2$ occur. For $d=1$ the multiplicity form is symmetric. Suppose $d=2$. Under (i) the dimension in \eqref{eq:fixed} is three. At a Hamilton factor there would then be a nonzero fixed quaternion $u$ of reduced trace zero. Supported on this factor, $uu^\dagger=u^2$ is a negative real scalar there, contradicting positivity. This proves (ii).

Under (ii) each real factor for $d=2$ is $M_2(\R)$. An involution fixing the scalars is adjoint to a symmetric or alternating form. Indeed composing with transpose gives an inner automorphism, and squaring the involution forces its defining matrix to be equal to its transpose up to sign. In an alternating basis the matrix $\operatorname{diag}(1,-1)$ has adjoint equal to its negative, contradicting positivity. Hence the fixed dimension is three. Formula \eqref{eq:fixed} now gives (iii), which implies (i).
\end{proof}

It follows in the direction starting with $(A,\eta)$ that each four-dimensional constituent has two labels $0$ and two labels $1$ at \emph{each} embedding. In fact self-duality up to $\chi_l$ makes the multiset invariant under $a\mapsto 1-a$. This verifies the precise input of \cref{lem:rec} without a regularity hypothesis.

\section{The marked field and all finite places}\label{sec:local}

For a fixed $A$ satisfying \eqref{eq:objects}, use a constituent with $\iota\sigma=\eta$ in \cref{lem:rec,lem:pole} to obtain $\Pi$. We must show that changing the comparison isomorphism while preserving the marking leaves $\Pi$ unchanged, including its ramified factors.

\subsection{Good traces}

At every place $v$ of good reduction there is a polynomial $P_v\in E[X]$ giving the characteristic polynomials in the convention $\det(1-X\Phi_v)$ of the $U_{l,\sigma}$ for all $l\nmid q_v$, via $\sigma$. Its negative linear coefficients generate $E$ after deletion of any finite set. This is the trace calculation in \cite[Corollary~7.1]{XVII}. We recall why multiplicity does not change the field.

For $a\in E$ and $j\geq 1$, specialize $a$ to the reduction and take the trace of $a\Phi_v^j$ there, using the Frobenius endomorphism. The trace is rational and independent of $l$ by clearing denominators and applying \cite[Ch.~I, Proposition~10.20]{Milne}. The resulting functional of $a$ has the form $d\operatorname{Tr}_{E/\Q}(a c_{v,j})$ for a unique $c_{v,j}\in E$. By \eqref{eq:blocks} and independence of embeddings,
\begin{equation}\label{eq:traces}
               \tr U_{l,\sigma}(\Phi_v^j)=\sigma(c_{v,j}).
\end{equation}
Newton's identities give $P_v$. If the $c_{v,1}$ on a cofinite set generated a proper subfield, two distinct embeddings into $\overline{\Q}_l$ agreeing there would give equal traces on a dense set of Frobenius conjugacy classes. Chebotarev density and semisimplicity would identify the two types, contrary to \eqref{eq:blocks}.

By \eqref{eq:match} the arithmetic Frobenius class corresponds at good places to the Satake class of $\Sigma^\vee=\Pi|\det|^{-1/2}$, using \cref{lem:pole}. In particular
\[
                  q_v^{1/2}\tr A_v(\Pi)=\eta(c_{v,1}).
\]
These cofinite traces determine $\Pi$ by \cite[Lemma~15.1]{VIII}. This proves independence of the auxiliary choices.

\subsection{Ramified Euler factors}

Fix any finite $v$, choose $\ell\nmid q_v$, and put $(W,r,N)=\WD_v(U_{\ell,\sigma})$. Write $I_v$ for inertia. In the covariant convention the polynomial to transport by $\iota$ is
\begin{equation}\label{eq:coinv}
 Q_v(U_{\ell,\sigma},X)=
   \det\bigl(1-Xr(\Phi_v)\mid (W/NW)^{I_v}\bigr).
\end{equation}
Indeed the dual of $W/NW$ is $\ker N^\vee$, and inertia invariants commute with duality for the finite Weil inertia image. Geometric Frobenius on this dual and arithmetic Frobenius in \eqref{eq:coinv} have the same eigenvalues. Thus \cite[(18.3) and Corollary~18.3]{VIII} give
\[
       \iota Q_v(U_{\ell,\sigma},X)=P_{\Pi,v}(X).
\]
Taking the full Weil space here could change the polynomial. For example a single unramified string of length two contributes just one linear factor.

For $\gamma\in\Aut(\C/\eta(E))$, replace $\iota$ by $\gamma\iota$. The preceding good-trace argument fixes $\Pi$, whereas applying the new comparison to \eqref{eq:coinv} gives $\gamma P_{\Pi,v}$. Thus $P_{\Pi,v}$ has coefficients in $\eta(E)$. We used that the common fixed field of these automorphisms is $\eta(E)$, by separability on algebraic elements and extension of a transcendence basis otherwise. This argument transports the arithmetic polynomial directly, so it requires no choice of $\gamma$ fixing $\sqrt{q_v}$.

Write $P_v=\eta^{-1}P_{\Pi,v}$. Any second embedding $\eta'$ is $\gamma\eta$ for some automorphism of $\C$. Using the same $U_{\ell,\sigma}$ with $\gamma\iota$ gives $\eta'(P_v)$, and the same conductor exponent. Indeed the conductor of a Weil--Deligne pair is
\begin{equation}\label{eq:cond}
              a(W)=\dim W-\dim(\ker N)^{I_v}+\Swan(r),
\end{equation}
unchanged by scalar transport, duality or an unramified twist
\cite[\S2.1]{VIII}. We may therefore use a single $\ell$ and a single comparison, varying $\sigma$ in \eqref{eq:blocks}. For the full module $H^1_{\mathrm{\acute et}}(A_{\overline F},\Q_\ell)=(V_\ell A)^\vee$, inertia invariants are computed by the inertia-fixed kernel of dual monodromy. Taking direct sums multiplies Euler polynomials and adds conductor exponents. This gives both product and conductor assertions of \cref{prop:ar}.

\begin{proof}[Completion of the proof of \cref{prop:ar}]
Starting with $\Pi$, \cref{lem:rec,lem:pole} give a symplectic $U$. Realization and \cref{prop:sign} give an object $(A,\eta)$ of $\calA(F)$. Starting with the pair, \eqref{eq:blocks} and \cref{prop:sign} select the required simple type, and \cref{lem:rec,lem:pole} recover a member of $\calX(F)$. With the same $\ell$ and $\iota$ the two operations preserve $U$ and are inverse by reciprocity and uniqueness up to isogeny. An intertwining isogeny preserves the marking because it transports the scalar action on the selected type. Independence of the choices in the direction from pairs now gives it for the inverse as well. The polynomial comparison applies at every spherical place, so adding back the finitely many traces omitted earlier does not enlarge the field.
\end{proof}

\subsection{Descent of the spin representation}

For comparison with the numerical tests below, the full Galois representations determine $D$ by a coefficient descent criterion. The argument is the one in \cite[Propositions~6.2 and~6.4]{FFG}, applied directly to the central blocks in \eqref{eq:blocks}.

\begin{corollary}\label{cor:descent}
Let $\lambda\mid\ell$ be a finite place of $E$ and let $\sigma:E\hookrightarrow\Ql$ induce $\lambda$. The representation $U_{\ell,\sigma}$ has a model over $E_\lambda$ if and only if $D\otimes_E E_\lambda$ is split. In particular $d=1$ if and only if this descent holds at every finite place of $E$.
\end{corollary}
\begin{proof}
Write $V_\lambda$ for the $\lambda$-factor of $V_\ell A$ under $E\otimes_\Q\Q_\ell$. Its Galois commutant over $E_\lambda$ is $D\otimes_E E_\lambda$. When this is split a minimal idempotent cuts out the required model. Conversely, for any such model $U_0$, the two $E_\lambda$-representations $V_\lambda$ and $U_0^{\oplus d}$ become isomorphic over $\Ql$. They are already isomorphic over $E_\lambda$, since the determinant is nonzero somewhere on the scalar extension of their intertwiner space and $E_\lambda$ is infinite. The commutant is thus $M_d(E_\lambda)$ by absolute irreducibility. All real places split by \cref{prop:sign}, so the final assertion follows from the injectivity of the global-to-local Brauer map \cite[Ch.~VIII, Theorem~4.2]{CFT}.
\end{proof}

\section{The holomorphic member at minimal level}\label{sec:packets}

The spin transfer in the definition of $\calH(F)$ is unique by its unramified data. We explain why it has an inverse with both the specified infinity type and the exact finite level.

\begin{proof}[Proof of \cref{prop:pkt}]
At scalar weight two the real spin parameter in unitary normalization is $I_1\oplus I_1$. In \cite[(4.3.3)]{typical} one sets $(w,m_1,m_2)=(0,1,0)$. The minimal holomorphic $U(2)$-type is then $\det^2$ by \cite[Lemma~2.6.1(2) and the preceding formula]{BCGP}. The two members of the packet are the holomorphic and generic limits of discrete series, as in \cite[(1.12)]{Sch}. This proves that transfer takes values in $\calX(F)$.

In the other direction, let $\Pi\in\calX(F)$. Its infinitesimal character satisfies
\[
  (\tfrac12,\tfrac12,-\tfrac12,-\tfrac12)
     -(\tfrac32,\tfrac12,-\tfrac12,-\tfrac32)=(-1,0,0,1).
\]
Thus $\Pi$ is $C$-algebraic despite the repeated weights. The general-type packet theorem \cite[Theorem~2.9.3]{BCGP} applies by \eqref{eq:pole}. It allows every choice of local members spherical almost everywhere, with multiplicity one in the discrete spectrum, and gives cuspidality here. The global component group is trivial \cite[Remark~6.1.8(a)]{GT}. See also \cite[\S1.8.22]{BCGP2} for stability and cuspidality.

Choose the holomorphic member at every real place. At a finite place, \cite[Theorem~1.1(ii)]{Sch} identifies the unique paramodular member of a general-type packet with its generic member. It is spherical almost everywhere since a spherical member already has a level-zero vector. At the minimal exponent the fixed space has dimension one by \cite[Theorem~7.5.1]{RS}. For a local additive character of conductor zero, \cite[Theorem~2.3.5]{JLRS} gives
\[
   \epsilon(s,\rec_v(\Pi_v))=\epsilon_v q_v^{-a_v(\pi)(s-1/2)}
      \qquad (\epsilon_v\in\{1,-1\}).
\]
The exponent is therefore the Artin conductor of the spin parameter. This comparison covers supercuspidal members and places above $2$ as well. Taking the restricted tensor product gives the desired representation. Its line is the product of the scalar holomorphic lowest weight lines and the local newvector lines. Every choice just made is forced by the conditions on $\calH(F)$.
\end{proof}

\paragraph{Inputs to the packet theorem.}
The missing references discussed in \cite[\S1.6]{BCGP2} are addressed by Atobe et al.\ \cite[Introduction]{AGI} and, for the twisted weighted fundamental lemma, by Halleck-Dub\'e \cite[Theorems~1.1 and~1.4, \S1.14]{HD}. In the stabilization argument the finitely many excluded residue characteristics can be put into the auxiliary set of places. The local parameter comparison above is still used at every finite place. See also \cite[Introduction]{GST}. In the summary for $F=\Q$ in \cite[Proposition~7.5.1]{BCGP2} the central character is $|\cdot|^2$. Twisting by $|\nu|^{-1}$, where $\nu$ denotes the similitude, gives our convention in parts (1)--(3). This twist is trivial on compact subgroups and preserves the conductor of the spin parameter. We obtain the Galois conductor comparison from \eqref{eq:match} and \eqref{eq:cond}, independently of the regularity hypothesis of part (4).

\section{Classical paramodular forms}\label{sec:classical}

For this section take $F=\Q$. We compute in the coordinates of \cite[(10.9)]{JLRS} and \cite[(4.2.3)]{typical}. The simultaneous permutation $(1\,2)(3\,4)$ is symplectic for the standard block alternating form. It takes the lattice $\operatorname{diag}(1,1,N,1)\Z^4$ of \cite[\S1]{BK} to $\operatorname{diag}(1,1,1,N)\Z^4$. We transport the group, the lift and old spaces, and the double cosets together by this change of basis.

\subsection{The orthogonal complement of the lifts}

At level $N$ take the orthogonal complement of the images of the three paramodular level-raising operators from lower levels, as in \cite[\S2.2]{Sch}. A Hecke eigenline in this newspace is a line of simultaneous eigenvectors for the spherical Hecke algebras away from $N$. Adelization and its inverse at these compact subgroups are given in \cite[Lemma~10.2.1]{JLRS}.

\begin{lemma}\label{lem:new}
Without a rationality condition, the weight-two newform lines of level $N$ orthogonal to the Gritsenko lifts correspond exactly to the $\pi\in\calH(\Q)$ of minimal level $N$.
\end{lemma}

\begin{proof}
By \cite[Corollary~5.4 and Theorem~5.5]{CAP}, a paramodular eigenform generates an irreducible cuspidal representation of general type or Saito--Kurokawa type. Its conductor equals the given level precisely in the newspace, and the good eigenvalues determine a newform up to scaling. For the exclusion of the Yoshida type see \cite[Lemma~2.5]{Sch}. The local packet characters are trivial at all finite places and nontrivial at the single real place. Over a totally real field of even degree the latter signs could cancel. The exclusion of Soudry and Howe--Piatetski-Shapiro packets in \cite[Proposition~5.1]{CAP} uses finite ramification of nontrivial quadratic characters of $\Q$.

We recall the identification of the lift space from \cite[\S10.3]{BCGP} in the case needed here. The Gritsenko image is spanned by lifts of Jacobi eigenforms for the good Hecke operators. They have Saito--Kurokawa type \cite[Remark~2.2]{Sch}, so are perpendicular to general type. Conversely, for a Saito--Kurokawa newform, \cite[Table~2, (26), Proposition~5.2 and Theorem~5.3]{CAP} force the quadratic character of the packet to be trivial and all finite members to be the base points. The holomorphic choice at infinity has packet sign $-1$. Thus the elliptic newform in the parameter has weight two and root number $-1$, and the conductor computation in the proof of that theorem gives its level $N$.

The Jacobi newspace correspondence \cite[\S3, pp.~136--138, in particular (ii) on p.~138]{SZ} gives a Jacobi cusp eigenform of weight two and index $N$ with these elliptic data. Its additive lift is nonzero, since the first Fourier--Jacobi coefficient recovers the input \cite[\S6.1]{typical}. For the elliptic newform $g$, Brown and Pitale \cite[\S2.3, Lemma~2.6(ii) and the remark following it]{BP} identify the representation of this paramodular lift as $\mathrm{SK}(\pi_g,\{\infty\})$ for every level $N$, including nonsquarefree levels. In particular its good spin polynomials are
\[
           (1-X)(1-pX)(1-a_p(g)X+pX^2)
                  \qquad(p\nmid N),
\]
as in \cite[p.~5]{BK} and \cite[Theorem~5.3(i)]{CAP}. By \cite[Proposition~5.2(ii)]{CAP} it belongs to the unique representation just described. Since that representation has conductor $N$, the lift is already at minimal level. It spans the original line. This last step only uses one-dimensionality at minimal level.

For general type, \cite[Theorem~2.6]{Sch} supplies the cuspidal transfer and the exact level statement. Conversely, the line in \cref{prop:pkt} gives a classical form by inverse adelization. It belongs to the newspace since a level-raising image comes from a representation with a vector of smaller level at some prime. Equivalently one can apply \cite[Theorems~2.3.2 and~12.1.1]{JLRS}. This proves the claim.
\end{proof}

\subsection{Hecke normalization at bad primes}

We use the operators $T(1,1,p,p)$, $T(1,p,p,p^2)$ and $w_p$ of \cite[\S10.2]{JLRS}. At good primes the first two generate the spherical eigenvalue data with fixed central character. For a newform write $\lambda_p,\mu_p$ for the local eigenvalues of $T_{0,1},T_{1,0}$ and $\epsilon_p$ for the Atkin--Lehner sign. By \cite[Lemma~10.2.3 and Theorem~12.1.1]{JLRS} the three classical eigenvalues at weight two are $\lambda_p/p,\mu_p/p^2,\epsilon_p$.

\begin{table}[ht]
\centering
\caption{The first two coefficients of the arithmetic spin polynomial at a prime $p$. The level exponent is $a=\ord_p N$. A missing coefficient is zero.}\label{tab:hecke}
\begin{tabular}{@{}ccc@{}}
\toprule
 $a$ & $[X]P_{\pi,p}$ & $[X^2]P_{\pi,p}$\\
\midrule
 $0$ & $-\lambda_p/p$ & $\mu_p/p+p+p^{-1}$\\
 $1$ & $-(\lambda_p+\epsilon_p)/p$ & $\mu_p/p+p$\\
 $\ge 2$ & $-\lambda_p/p$ & $\mu_p/p+p$\\
\bottomrule
\end{tabular}
\end{table}

Substitution of $p^{1/2}X$ for $p^{-s}$ in \cite[(2.13)--(2.15)]{Sch} gives \cref{tab:hecke}. In particular the linear term at $p\parallel N$ requires the sign. Away from $N$ the negative linear coefficient is the usual $T(p)$ eigenvalue, in agreement with \cite[(4.2.18)]{typical}. Thus rationality at almost all good primes gives $E_\pi=\Q$. Conversely, if $E_\pi=\Q$, \cref{thm:real} makes all these coefficients rational, and solving the two identities in each row gives rationality of both Hecke eigenvalues at every prime.

\rationaltheorem*
\begin{proof}
Combine \cref{lem:new,thm:real} and the rationality calculation. The condition on the center is $E=\Q$. For $d=1$ the integral endomorphism ring is a unital order in $\Q$ and hence equals $\Z$. For $d=2$ the algebra is indefinite quaternion division. Conversely the endomorphism condition in each of the two sets implies simplicity by complete reducibility. Formula \eqref{eq:product} now gives conductor $N^d$ and \eqref{eq:q} at every prime.

To check the characterization by almost all primes, take a proposed match and compare it with the form obtained from the proposed variety. Their local polynomials have equal $d$th powers almost everywhere. Both have constant term one, so the polynomials agree. Their transfers are identical by strong multiplicity one, and \cref{prop:pkt,lem:new} give the same line. The bijection then gives the same isogeny class.
\end{proof}

\subsection{The excluded real form}\label{sec:definite}

The example in \cite[\S10.4.1]{BCGP} illustrates why the restriction at infinity cannot be dropped. We use the explicit extension of Bhattacharjee \cite[Example~7.3 and Lemma~A.4]{Deep} and check a choice of elliptic curve. Let $a=\sqrt2$, $b=\sqrt3$, $u=(2+a)(3+b)$ and $L=\Q(a,b,\sqrt u)$. The involutions changing the signs of $a$ and $b$ separately lift by multiplying $\sqrt u$ by $a/(2+a)$ and $ab/(3+b)$, respectively. Indeed the squares of these multipliers are the corresponding conjugate ratios of $u$. The first multiplier has product $-1$ with its conjugate under $a\mapsto-a$, which rules out a square root in $\Q(a,b)$. Each lift squares to the involution negating $\sqrt u$, and the two lifts commute up to that involution. Thus $L/\Q$ has group $Q_8$, and it is totally real because all conjugates of $u$ are positive.

Take $C:y^2=x^3-x+1$. At $5,7$ the point counts including infinity are $8,12$, giving Frobenius discriminants $-16,-12$. If the eigenvalue ratio $r$ were a root of unity, then $2+r+r^{-1}$ would be an algebraic integer. This number is the square of the trace divided by the prime, respectively $4/5$ and $16/7$. Thus no positive power has coincident eigenvalues. Over $\Q_{17}$ the first discriminant is a square and the second is not. The centralizers of all positive powers are therefore split and nonsplit quadratic algebras, respectively. Geometric complex multiplication would be defined over a finite extension and would commute with suitable powers at both primes. After extension to $\Q_{17}$ its quadratic algebra would equal both centralizers, an impossibility. Thus $\End_{\overline\Q} C=\Z$.

Let $Q_8$ act by left multiplication on the lattice spanned by $1,i,j,ij$ in $H=(-1,-1)_\Q$. The signed permutation matrices give a descent datum on $C_L^4$. For the descended variety $B$, taking invariants in $M_4(\Q)$ gives
\[
        \End_\Q^0 B=\End_{\Q[Q_8]}(H)=H^{\op},
\]
since the group spans $H$ and the commutant consists of right multiplications. Thus $B$ is simple and its Tate module over $\Ql$ consists of two copies of a four-dimensional simple type. Its conductor is a square by additivity. A match with a line of $\calP_N$ would identify that type with the alternating one of \cref{lem:pole} by taking constant-term-one square roots at good primes and applying Chebotarev. This contradicts \cref{prop:sign}, in agreement with \cite[Theorem~B(b)]{Deep}.

\section{A local test at places of nonzero monodromy}\label{sec:toric}

Return to a pair in \cref{thm:real}. We identify $E$ with $\eta(E)$ when writing character values. Write $N_v$ for the monodromy operator on the four-dimensional spin parameter. For a Weil character $\xi$ write $\xi[2]$ for the tensor product of $\xi$ with the standard two-dimensional representation of the Deligne $\SL_2$. This notation refers to the unitary parameter before the shift in \eqref{eq:spin}.

The toric rank argument of \cite[proof of Proposition~8.4]{BK} restricts conductors. In rank two, Wu \cite[Lemma~2]{Wu} uses a dimension obstruction to rule out nonzero monodromy in the quaternionic case. In rank four the dimension bound allows a full torus. In that case its descent action imposes a further restriction.

\begin{theorem}\label{thm:toric}
Suppose $d=2$. At each finite place $v$ with $N_v\ne 0$ there is a finite-order character $\xi$ of $W_{F_v}$ such that
\begin{equation}\label{eq:toric}
      \rec_v(\Pi_v)=\xi[2]\oplus\xi^{-1}[2].
\end{equation}
In particular $\rank N_v=2$. If $m$ is the order of $\xi$, then
$\zeta_m+\zeta_m^{-1}\in E$ and, for $m>2$, the field $E(\zeta_m)$ embeds into $D$ over $E$. Explicitly,
\[
 (a_v(\pi),P_{\pi,v}(X))=
 \begin{cases}
  (2,(1-\alpha X)(1-\alpha^{-1}X)) & \xi\text{ unramified},\\
  (4a(\xi),1) & \xi\text{ ramified},
 \end{cases}
 \qquad \alpha=\xi(\Phi_v).
\]
For $E=\Q$ one has $m\in\{1,2,3,4,6\}$.
\end{theorem}

\begin{proof}
Choose $\ell\nmid q_v$ and a finite Galois extension $M/F_v$ over which $A$ has semistable reduction and the Weil part of $\WD_v(V_\ell A)$ is trivial on $I_M$. Let $T$ be the torus of the connected special fiber of the N\'eron model over $M$, and write $t=\dim T$. We use semistable reduction and the N\'eron mapping property as in \cite[Ch.~I, Remark~17.2 and Theorem~17.3]{Milne}. The mapping property extends the action of the integral endomorphisms and the semilinear descent data to the model. Both preserve $T$, the maximal connected affine subgroup.

Put $V=V_\ell A$ and denote its monodromy by $\mathcal N$. Over $M$ we have
\begin{equation}\label{eq:torus}
       V^{I_M}=\ker\mathcal N,\qquad
       \dim V^{I_M}=t+2(\dim A-t)=2\dim A-t .
\end{equation}
The first equality follows from the exponential description of unipotent inertia. For the second, reduction identifies inertia invariants with the rational Tate module of the connected special fiber. Indeed over the maximal unramified extension smooth reduction is surjective with uniquely $\ell$-divisible kernel, and the finite component group contributes no Tate module. The torus and the abelian quotient then give the two terms in the dimension formula. See also \cite[proof of Lemma~4.1]{BSD}. This description is functorial for the descent action.

By \eqref{eq:match}, nonzero $N_v$ forces $\mathcal N\ne 0$, so $t>0$. The rational cocharacter space $X=X_*(T_{\bar k})\otimes\Q$, where $\bar k$ is an algebraic closure of the residue field, is a left $D$-module. Since $\dim_\Q D=4g=\dim A$ and $t\leq\dim A$, it follows that $t=4g$ and $X$ is free of rank one over $D$. In particular the whole connected special fiber is toric, and
\begin{equation}\label{eq:ker}
         \ker\mathcal N=X\otimes_\Q\Q_\ell(1)
\end{equation}
as a module with Weil action. The action on $X$ factors through a finite group. Indeed the torus splits after a finite residue field extension and the extension $M/F_v$ is finite Galois. This action commutes with $D$, hence lands in $(D^{\op})^\times$.

Embed $D^{\op}$ into $M_2(\R)$ through a real place of $E$. The finite image preserves a positive definite form by averaging. An orientation-reversing element of this orthogonal group would be a reflection. This is impossible, since the only elements of square one in a division algebra of characteristic zero are $\pm 1$. The image is therefore cyclic. A generator $h$ of order $m>2$ is noncentral, since $E$ is totally real. It generates a quadratic subfield $E[h]$ of $D^{\op}$, also a subfield of $D$ via quaternion conjugation. At the chosen complex marking its eigenvalues are a primitive $m$th root and its inverse. This follows from the reduced characteristic polynomial of $h$, whose two roots are conjugate over the real field $E$. The scalar cases $m=1,2$ give the same inverse-pair description. This proves the assertions about $E$ and $m$, including the rational case by $\varphi(m)\leq2$.

In the $\eta$-block the left regular module of $M_2$ has a two-dimensional multiplicity space for the left action, carrying the right action just described. More explicitly, write $M_2(\C)=\C^2\otimes(\C^2)^\vee$ with left multiplication on the first factor. Left multiplication by a rank-one idempotent leaves one copy of the two-dimensional right module. Thus \eqref{eq:ker} on one Tate constituent has Weil characters $\chi_\ell\xi$ and $\chi_\ell\xi^{-1}$ after transport of scalars.

Finally, $\ker\mathcal N$ is totally isotropic for the polarization. Choose $b>0$ killing the finite image on $X$. Then $\Phi_v^b$ acts by $q_v^b$ both on $\ker\mathcal N$ and on the target of the pairing. The two arguments together would scale the pairing by $q_v^{2b}$. Differentiating the inertia invariance of the pairing gives $\im\mathcal N=(\ker\mathcal N)^\perp$. Since the kernel has half the total dimension, image and kernel coincide. Each monodromy string consequently has length two. Removing the half twist of \eqref{eq:match} and the highest-weight factor $|\cdot|_v^{1/2}$ of such a string leaves exactly $\xi$ and $\xi^{-1}$, proving \eqref{eq:toric}.

For an unramified character each string has conductor exponent one and contributes the factor $1-\xi(\Phi_v)^{-1}X$ in arithmetic normalization. For a ramified character the inertia-fixed kernel is zero and \eqref{eq:cond} gives $2+2\Swan(\xi)=2a(\xi)$ per string. This proves the formulas.
\end{proof}

Thus even at a square level, rank-one monodromy or a length-two string with an irreducible two-dimensional Weil factor certifies $d=1$.

\begin{corollary}\label{cor:once}
If $a_v(\pi)=1$ for some finite $v$, then $d=1$.
\end{corollary}
\begin{proof}
For $N_v\ne0$ this follows from \cref{thm:toric}. If $N_v=0$, the finite inertia image acts symplectically. Its fixed space is nondegenerate, since averaging over inertia is a self-adjoint projection. Nontrivial inertia therefore has fixed space of codimension at least two, while trivial inertia gives conductor zero. Formula \eqref{eq:cond} excludes exponent one in either case.
\end{proof}

\section{Orders of vanishing of a single spin factor}\label{sec:orders}

Let $K/F$ be any finite extension and $L/K$ a finite Galois extension with group $G$. For a finite-dimensional complex representation $\tau$ of $G$ let $L_K(\pi,\spin\otimes\tau,s)$ denote the arithmetic $L$-function obtained by restricting the four-dimensional parameter to $K$ and twisting by $\tau$. More precisely, at $w\mid v$ restrict the parameter of $\Pi_v|\det|^{-1/2}$ to $W_{K_w}$ with its monodromy, tensor with $\tau|_{W_{K_w}}$ and take the local factor with geometric Frobenius. This agrees with the operations of \cite[Theorems~15.3, 16.2 and~18.1]{VIII}. We do not require the base change to be cuspidal or $K/F$ to be Galois.

\Needspace{8\baselineskip}
\begin{theorem}\label{thm:orders}
For the pair of \cref{thm:real} these functions are holomorphic near $1$. If $\tau$ is defined over $\Q$, with rational model $\tau_0$, then
\begin{equation}\label{eq:rank}
 \ord_{s=1} L_K(\pi,\spin\otimes\tau,s)
   = \frac{\dim_\Q\Hom_{\Q[G]}(\tau_0,A(L)\otimes_\Z\Q)}{dg}
   \ \in\ d\Z_{\geq 0}.
\end{equation}
In particular the untwisted order over $K$ is $\rank A(K)/(dg)$. An odd order for any twist admitting a rational model forces $d=1$.
\end{theorem}

\begin{proof}
In the factor of $D\otimes_\Q\overline\Q$ indexed by $\eta$, take a rank-one matrix idempotent $e$, zero on the other factors. It also acts over $K$, even if new endomorphisms appear there. Under compatible embeddings into $\Ql$, its image on $V_\ell A$ after scalar extension is one copy of the selected $U$. Its pullback action on first cohomology is on the right, and $H^1 e$ is the dual of $eV_\ell A$ after scalar extension. By \eqref{eq:match}, this dual has parameter $\Sigma^\vee=\Pi|\det|^{-1/2}$. This also identifies the ramified factors after restriction and twisting, with the inertia invariants taken \emph{after} tensoring.

Apply OpenAI's individual rank theorem \cite[Definition~7.1 and Theorem~7.2]{BSD} to $A/K$, $L/K$, $e$ and $\tau$. The local definition just checked gives holomorphy near $1$ and
\begin{equation}\label{eq:ord}
 \ord_{s=1} L_K(\pi,\spin\otimes\tau,s)
   =\dim_\C\Hom_{\C[G]}(\tau,e(A(L)\otimes_\Z\C)).
\end{equation}
For a rational model, $Y=\Hom_{\Q[G]}(\tau_0,A(L)\otimes_\Z\Q)$ is a left $D$-module since the $D$-action commutes with $G$. The right side of \eqref{eq:ord} is $\dim_\C e(Y\otimes_\Q\C)$. Each copy of the regular left $D$-module has rational dimension $d^2g$ and contributes a single row of length $d$ after this projection. This proves \eqref{eq:rank}. Taking the trivial representation gives the formula over $K$.
\end{proof}

\subsection{Irreducible complex twists}

The relevant divisibility for an arbitrary irreducible twist depends on both simple algebras. For the whole abelian variety the familiar obstruction is the Schur index of the twist \cite[Theorem~2.5]{BD}, \cite[discussion following Lemma~7.11]{BSD}. A single spin factor involves the index after combining the two actions.

Let $\tau$ now be complex irreducible. Let $C_\tau$ be the simple factor of $\Q[G]$ acting on $\tau$, and identify its center with its image $T_\tau$ in $\C$ under this action. Write $M=\eta(E)T_\tau$ and put
\[
   B_{\eta,\tau}=
       (D\otimes_{E,\eta} M)\otimes_M (C_\tau\otimes_{T_\tau}M).
\]
For a central simple algebra $B=M_r(\Delta)$ with division algebra $\Delta$ over its center $M$, write $\ind B=\sqrt{[\Delta:M]}$.

\begin{proposition}\label{prop:schur}
The integer in \eqref{eq:ord} is divisible by $\ind B_{\eta,\tau}$.
\end{proposition}
\begin{proof}
The rational point space $A(L)\otimes_\Z\Q$ is a left module over $D\otimes_\Q\Q[G]$. Project to the $C_\tau$ factor and then to the factor of $E\otimes_\Q T_\tau$ specified by the homomorphism $x\otimes y\mapsto\eta(x)y$. This is a field factor since the tensor product is finite \'etale, and its image is $M$. The projected space is a left $B_{\eta,\tau}$-module. Extending this factor along $M\subset\C$ gives precisely the simultaneous block for $\eta$ and $\tau$, since the chosen complex block of $C_\tau$ is $\End_\C(\tau)$.

Write $B_{\eta,\tau}=M_r(\Delta)$ and $h=\ind B_{\eta,\tau}$. Every simple left module is a column $\Delta^r$. After extension to $\C$ this column is the space of $rh$ by $h$ matrices, or $h$ copies of the simple complex module. Here that simple module is $\C^d\otimes\tau$. Each copy contributes one to the dimension in \eqref{eq:ord} after taking $e$ and applying $\Hom_{\C[G]}(\tau,-)$. The asserted divisibility follows by additivity.
\end{proof}

For example, if $\tau$ is realized over $T_\tau$, then $C_\tau$ is split. When $d=2$ and $[M:\eta(E)]$ is odd, $D$ remains division over $M$. Indeed a splitting would give a left $D$-action on $M^2$, forcing $4\mid 2[M:\eta(E)]$. Thus these possibly nonrational twists still give even order on the quaternionic branch.

\section{Concluding remarks}

The correspondence determines a simple isogeny class. It does not specify a polarization, an integral endomorphism order within that class, or equations for a representative. The local and analytic tests are sufficient ways to rule out quaternionic multiplication. Beyond the descent criterion of \cref{cor:descent}, it would be useful to recognize the quaternionic case from a finite list of computable data, particularly for forms with potentially good reduction everywhere and even orders in all the rational twists examined. Over a totally real field the separate question of describing the full orthogonal complement of lifts would also require controlling packets outside general type.

\section*{Use of artificial intelligence}
OpenAI models were used extensively to develop and check the arguments, search and compare sources, and draft and revise the manuscript. These checks do not constitute external peer review or formal verification. The cited mathematical preprints by OpenAI are separate inputs to the proofs.

\begingroup
\small
\raggedright
\bibliographystyle{alpha}
\bibliography{refs}
\endgroup
\end{document}